\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[textwidth=162mm,textheight=244mm,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{hyperref}
\hypersetup{hidelinks,pdfauthor={Guangfu Wang},
 pdftitle={Regular partial cubes of girth six and Marc's conjecture},
 pdfsubject={Metric graph theory},
 pdfkeywords={partial cube, vertex transitivity, middle levels graph, girth, convex cycle}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\bits}{\{0,1\}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\texttt{doi:#1}}}}
\title{\vspace*{-1.4em}\bfseries\Large Regular partial cubes of girth six and Marc's conjecture}
\author{Guangfu Wang\\[5pt]
\small School of Mathematics and Information Sciences, Yantai University\\[-1pt]
\small Yantai, Shandong 264005, China\\[1pt]
\small Correspondence: \href{mailto:gfwang@ytu.edu.cn}{\texttt{gfwang@ytu.edu.cn}}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove that every finite $k$-regular partial cube of girth six is
isomorphic to the inclusion graph on the $(k-1)$- and $k$-subsets of
a $(2k-1)$-element set. This strengthens Marc's conjecture by replacing
vertex transitivity with regularity. We first show that in a partial
cube with no $4$-cycles, distinct edges leaving a convex cycle of length
at least eight have distinct coordinate labels. Applying this result
to a longest unique geodesic in a finite regular partial cube of girth
six, we show that every three-edge path in the graph lies on a convex
$6$-cycle.
\end{abstract}

{\small\noindent\textbf{Keywords.} Partial cube, vertex transitivity,
middle levels graph, girth, convex cycle.\par
\par}

\section{Introduction}
All graphs under consideration are finite, simple, undirected and connected.
For a graph $G$, let $V(G)$ be its vertex set, $G[X]$ the subgraph
induced by $X\subseteq V(G)$, and $\deg_G(x)$ the degree of a vertex $x$.
A walk of length $q$ is a sequence of $q+1$ vertices in which consecutive
vertices are adjacent. It is closed if its endpoints coincide and is a
path if all its vertices are distinct. We write $d_G(x,y)$ for the length
of a shortest path, or \emph{geodesic}, between $x$ and $y$. A geodesic
is \emph{unique} if it is the only one between its endpoints.
A subgraph is \emph{isometric} if distances in it agree with those in $G$.
It is \emph{convex} if it contains every geodesic in $G$ between
its vertices. We write $C_q$ for a cycle of length $q$ and call a
$6$-cycle a hexagon. The girth of a graph containing a cycle is the length
of a shortest cycle. A graph is $C_4$-free if it contains no $4$-cycle.

The hypercube $Q_m$ has vertex set $\bits^m$, with two vertices
adjacent if they differ in exactly one coordinate. The Hamming
distance between two vertices is the number of coordinates in which
they differ. A \emph{partial cube} is a graph that admits an isometric
embedding into a hypercube, so that graph distance equals Hamming
distance. Djokovi\'c~\cite{Djokovic} characterized partial cubes in terms of the convexity of semicubes, while Winkler~\cite{Winkler} characterized them in terms of the transitivity of an edge relation, now known as the Djokovi\'c-Winkler relation. We identify
each subset of $[m]=\{1,\ldots,m\}$ with its characteristic vector
in $\bits^m$, taking $[0]=\varnothing$. Thus $U,V\subseteq[m]$ are
adjacent in $Q_m$ if and only
if their symmetric difference $U\mathbin{\triangle}V$ has size one.
Let $\binom{X}{j}$ be the set of $j$-subsets of $X$.

For $k\ge2$, the \emph{middle levels graph} $M_k$, also called the
doubled Odd graph, is the bipartite graph whose two parts, called the lower and upper levels, consist of all $(k-1)$-element subsets and all $k$-element subsets of $[2k-1]$, respectively.   A lower-level vertex  $A$ and an upper-level vertex $B$ are adjacent if and only if $A\subset B$. Equivalently, \[
 M_k=Q_{2k-1}\left[\binom{[2k-1]}{k-1}\cup\binom{[2k-1]}{k}\right].
\] Each lower-level vertex has exactly $k$ upper-level neighbors, obtained by adding one element, and each upper-level vertex has exactly $k$ lower-level neighbors, obtained by deleting one element. Hence $M_k$ is $k$-regular. Moreover, permutations of $[2k-1]$ act transitively on each level, and
complementation  interchanges the two levels. Thus $M_k$ is vertex-transitive.

To construct a path from $U$ to $V$ in $M_k$, start with $W=U$.
If $W\ne V$ and $W$ is on the lower level, then $|W|\le |V|$, so we
can add an element of $V\setminus W$. If $W\ne V$ and $W$ is on the
upper level, then $|W|\ge |V|$, so we can delete an element of
$W\setminus V$. Each step decreases the Hamming distance to $V$ by
one. We therefore reach $V$ in $|U\mathbin{\triangle}V|$ steps,
proving that $M_k$ is isometric in $Q_{2k-1}$.
The graph is bipartite. Two distinct lower vertices have at most
one common upper neighbor, namely their union if it has size $k$.
Hence there is no $4$-cycle. Fixing $k-2$ elements and adjoining
one or two of three other elements gives a hexagon. Thus $M_k$
has girth six.

A graph is \emph{distance-regular} if, for any vertices $x,y$ at
distance $i$, the numbers of neighbors of $y$ at distances $i-1$, $i$
and $i+1$ from $x$ depend only on $i$ (with zero neighbors at negative
distance). Weichsel~\cite{Weichsel} classified the distance-regular partial cubes
as hypercubes, even cycles and middle levels graphs. In particular,
the only distance-regular partial cubes of girth six are the middle
levels graphs, since $C_6\cong M_2$. Marc~\cite[Conjecture~1]{Marc}
conjectured that the middle levels graphs are the only finite vertex-transitive partial cubes of girth six. We prove a stronger result by replacing vertex transitivity with regularity.

\begin{theorem}\label{thm:classification}
For $k\ge2$, every finite $k$-regular partial cube of girth six is
isomorphic to $M_k$.
\end{theorem}

\begin{corollary}[Marc's conjecture]\label{cor:marc}
Every finite vertex-transitive partial cube of girth six is isomorphic
to a middle levels graph.
\end{corollary}

The corollary follows immediately from Theorem \ref{thm:classification}, since every vertex-transitive graph is regular. Moreover, since every distance-regular graph is regular, Theorem~\ref{thm:classification} extends the girth-six case of
Weichsel's classification to all regular partial cubes.

For $k=2$, a finite connected $2$-regular graph is a cycle, and the girth condition yields $G\cong C_6\cong M_2$. It remains to prove
Theorem~\ref{thm:classification} for $k\ge3$.

Marc~\cite{Girth} proved that every finite partial cube of minimum
degree at least three has girth at most six. Xie, Feng and
Xu~\cite{Arc} classified the nontrivial regular partial cubes that
are $2$-arc-transitive. Here $2$-arc-transitivity means that the
automorphism group acts transitively on ordered two-edge paths.
Their result settles Marc's conjecture under this additional assumption.
In a subsequent paper~\cite{Xie}, they proved the equivalence of
the following three conditions for a finite regular partial cube
$G$ of girth six.
\begin{enumerate}
\item[(i)] $G$ is isomorphic to a middle levels graph.
\item[(ii)] Every convex cycle of $G$ is a hexagon.
\item[(iii)] Every three-edge path in $G$ lies on a hexagon.
\end{enumerate}
They asked whether vertex transitivity forces (ii) or, equivalently,
(iii). See Theorem~4.2 and the question following it in the
\href{https://arxiv.org/pdf/2301.12200}{preprint version} of~\cite{Xie}.

We prove that every finite regular partial cube of girth six satisfies~(iii).
The key restriction concerns edges \emph{leaving} a cycle, that is,
edges with exactly one endpoint on the cycle. In a fixed isometric
embedding, the \emph{label} of an edge is the unique coordinate in which
its endpoints differ. Theorem~\ref{thm:outside} shows that distinct edges
leaving a convex cycle of length at least eight in a $C_4$-free partial
cube have distinct labels. In Section~\ref{sec:class} we apply this
restriction to extensions of a longest unique geodesic.
For completeness, we then give a direct reconstruction of the two
middle levels.

\section{Coordinates and unique geodesics}\label{sec:geo}

For background on partial cubes and their isometric embeddings,
see Ovchinnikov~\cite{Ovchinnikov}. Fix an isometric embedding of a
partial cube $G$ into a hypercube. Delete all constant coordinates
and index the remaining coordinates by $[m]$. Write
$\F\subseteq\bits^m$ for the image of $V(G)$. Since distance one
is preserved in both directions, we may identify $G$ with $Q_m[\F]$.
In particular, $G$ is bipartite, with the two parts distinguished by
the parity of the number of ones. For $x\in\F$ and $j\in[m]$,
write $x(j)$ for bit $j$ of $x$. For $S\subseteq[m]$ let
$x^S$ denote the vector obtained by
flipping the coordinates in $S$, and abbreviate $x^{\{i\}}$ to $x^i$.
Put
\[
 \D(x)=\{i\in[m]:x^i\in\F\}.
\]
We say that $i$ is \emph{available} at $x$ if $i\in\D(x)$.
Since the embedding is induced, each available label determines exactly
one incident edge and $|\D(x)|=\deg_G(x)$. We call an edge with label
$i$ an $i$-edge. If $xy$ is an edge and $t$ is available at both
endpoints with $t$ different from the label of $xy$, then $x^t$ and
$y^t$ are adjacent as well. Hence $x,y,y^t,x^t$ form a $4$-cycle.

Every remaining coordinate labels an edge, since any path between
vertices differing in that coordinate must change it. A \emph{face}
of the cube is obtained by fixing the values of some coordinates.
Fixing one further coordinate to $0$ or $1$ splits the face into two
\emph{layers}.

The Hamming distance between
the endpoints of a walk is the number of labels that occur an odd
number of times. Thus a walk is a geodesic if and only if its labels
are pairwise distinct. A geodesic flips precisely the coordinates in
which its endpoints differ, each exactly once.

The interval $I(x,y)$ is the set of vertices on geodesics from $x$
to $y$. A vertex $z$ lies in $I(x,y)$ if and only if
$d_G(x,z)+d_G(z,y)=d_G(x,y)$. At a coordinate where $x$ and $y$
differ, the contribution to either side is one. At a coordinate where
they agree, the left side exceeds the right side by two if $z$ differs
from them and by zero otherwise. Thus $I(x,y)$ consists of those
vertices that agree with $x$ and $y$ wherever the latter agree.
It follows that the subgraph induced by the vertices in any nonempty
face intersection is convex.

Every subpath of a unique
geodesic is itself a unique geodesic, since replacing it by a
different shortest path would contradict uniqueness.

\subsection{Two paths in a face}

Marc~\cite[Lemma~2.3]{Girth} showed that a nonunique geodesic in a
partial cube contains half of a convex cycle. We will need to locate
such a cycle at the end of an extended path and to specify the order
of the labels on the other half. We give a direct coordinate argument
for the case we need (compare Marc~\cite[Corollary~2.4]{Girth}).

\begin{lemma}\label{lem:face}
Let $P=x_0\ldots x_s$ be a unique geodesic in a partial cube $G$, where $s\ge2$, with
successive labels $a_1,\ldots,a_s$. Suppose that a label $t$ not on
$P$ is available at $x_0$ and $x_s$ and at no internal vertex of $P$.
The intersection of $G$ with the face through $x_0$ in which only
$a_1,\ldots,a_s,t$ vary is a convex $(2s+2)$-cycle. Within the layer
of this face opposite $P$, the unique path from $x_0^t$ to $x_s^t$
has labels $a_s,\ldots,a_1$ in this order.
\end{lemma}

\begin{proof}
By permuting and complementing coordinates we may take $x_0=\varnothing$
and $a_j=j$ for $1\le j\le s$. Then $x_j=[j]$ for $0\le j\le s$.
The vertices of $G$ in the layer $x(t)=0$ of this face are precisely
the vertices of $I(x_0,x_s)$. Uniqueness of $P$ therefore leaves exactly the prefixes
$[0],[1],\ldots,[s]$ in that layer.

Let $S\cup\{t\}$ be any vertex of $G$ in the layer $x(t)=1$ of
this face, where $S\subseteq[s]$. Suppose that $1\le i<j\le s$,
with $i\in S$ and $j\notin S$. Any geodesic from $S\cup\{t\}$ to
$[i]$ keeps coordinate $i$ equal to $1$ and coordinate $j$ equal to
$0$. It stays in the face and uses exactly one $t$-edge.
The endpoint of this edge in the original layer must be either
$\varnothing$, which lacks $i$, or $[s]$, which contains $j$.
Both are impossible. Thus $S$ is a suffix of $1,\ldots,s$.

A geodesic from $\{t\}$ to $[s]\cup\{t\}$ stays in the second layer
and adds one element at each step. Since there is exactly one suffix
of each size, this path accounts for all vertices in that layer
and adds the elements in the order $s,\ldots,1$. In either layer,
nonconsecutive vertices of the path differ in at least two
coordinates. The only edges between the layers are the $t$-edges
at the ends. Thus the entire face intersection is a $(2s+2)$-cycle,
which is convex.
\end{proof}

\subsection{Extending a unique geodesic}

A walk is \emph{nonbacktracking} if no edge is immediately followed
by the same edge in the opposite direction.

\begin{lemma}\label{lem:extend}
Let $G$ be a $C_4$-free partial cube, let $P=v_0\ldots v_n$ be a
unique geodesic of length $n\ge1$, and let $a_j$ label $v_{j-1}v_j$
for $1\le j\le n$. For $t\in\D(v_n)\setminus\{a_n\}$, the label
$t$ does not occur on $P$, and appending $v_nv_n^t$ to $P$ gives
a geodesic $Pv_n^t$. If this geodesic is nonunique, the set
\[
               \{j:0\le j<n,\ t\in\D(v_j)\}
\]
is nonempty. Its largest element $i$ satisfies $i\le n-2$.
The suffix $v_i\ldots v_nv_n^t$ is one half of a convex cycle.
The other half, read from $v_i$ to $v_n^t$, has label sequence
\[
                         t,a_n,a_{n-1},\ldots,a_{i+1}.
\]
\end{lemma}

\begin{proof}
If $t$ occurred on $P$, then $d_G(v_0,v_n^t)=n-1$. A geodesic
from $v_0$ to $v_n^t$, followed by the edge to $v_n$, would give
a second geodesic to $v_n$, since $v_n^t\ne v_{n-1}$. Thus $t$
is new and the extension is geodesic.

Suppose there is a second geodesic from $v_0$ to $v_n^t$.
Let $v_j$ be the last vertex of its common initial segment with
$Pv_n^t$. Then $j<n$, since the last step from $v_n$ to $v_n^t$
is forced. The remaining labels are precisely $a_{j+1},\ldots,a_n,t$.
If the next label on the second geodesic were not $t$, it would
therefore be some $a_h$ with $j+1<h\le n$, since the paths diverge
at $v_j$. The next vertex
$w=v_j^{a_h}$ would satisfy $d_G(w,v_n)=n-j-1$. Following the common
prefix to $v_j$, taking the edge to $w$ and then following a shortest
path to $v_n$ would give a different path of length
$j+1+(n-j-1)=n$ to $v_n$, contradicting uniqueness.
Thus $t\in\D(v_j)$.

Let $i$ be the largest index in $\{0,\ldots,n-1\}$ for which
$t\in\D(v_i)$. If $i=n-1$, the vertices $v_{n-1},v_n,v_n^t,v_{n-1}^t$
would form a $4$-cycle. Thus $n-i\ge2$. The subpath $v_i\ldots v_n$
is a unique geodesic, and $t$ is available at its endpoints but
at none of its internal vertices. Lemma~\ref{lem:face} gives the
claimed cycle and the order of the labels on the other half.
\end{proof}

\begin{corollary}\label{cor:walk}
Every closed nonbacktracking walk of positive length in a $C_4$-free
partial cube contains a contiguous geodesic segment of length at least
three with the following property. If its labels from $u$ to $v$ are
$b_1,\ldots,b_\ell$, there is also a geodesic from $u$ to $v$ with
labels $b_\ell,\ldots,b_1$.
\end{corollary}
\begin{proof}
Read the walk in the given order and let $h$ be the length of the
first prefix that is not a unique geodesic. Such a prefix exists
because the walk closes, and $h\ge2$ since a single edge is a unique
geodesic. The last step of this prefix does not backtrack. Applying
Lemma~\ref{lem:extend} to the preceding prefix of length $n=h-1$
shows that the prefix of length $h$ is a nonunique geodesic.
Writing $i$ for the index supplied by that lemma, we obtain the
required suffix of length $n-i+1\ge3$.
\end{proof}

\section{Edges leaving a convex cycle}\label{sec:outside}

We first establish the restriction on edges leaving a convex cycle.
The assumption on the length will be needed only to prove that the
labels of these edges are pairwise distinct.

\begin{theorem}\label{thm:outside}
In any isometric embedding of a $C_4$-free partial cube, the edges
leaving a convex cycle $C$ of length $2r\ge8$ have pairwise distinct
labels, all absent from $C$.
\end{theorem}

\begin{proof}
Fix an isometric embedding of the partial cube $G$ and write
$C=x_0x_1\ldots x_{2r-1}x_0$. Let $c_i$ be the label of $x_ix_{i+1}$,
with indices read modulo $2r$. Convexity implies that distances in
$C$ agree with those in $G$. Hence any $r$ consecutive edges form
a geodesic and have distinct labels. Successive occurrences of the
same label in cyclic order must therefore be at least $r$ positions
apart. There is room for at most two occurrences, and their number
must be even because the walk closes. Thus each label used on $C$
occurs twice, at opposite positions. In particular, $c_{i+r}=c_i$.
This argument applies to every isometric even cycle, including a hexagon.

Put $L=\{c_0,\ldots,c_{r-1}\}$. The vertices $x_0$ and $x_r$ differ
in precisely the coordinates of $L$. Hence the face through $x_0$
in which only these coordinates vary meets $\F$ in $I(x_0,x_r)$.
The two halves of $C$ are geodesics between $x_0$ and $x_r$,
so this interval contains $V(C)$. Convexity gives the reverse
inclusion. Moreover, any edge joining two vertices of $C$ belongs
to $C$, since an edge is itself a geodesic. If $a\in\D(x_i)\cap L$,
then $x_i^a$ lies in the same face and hence on $C$. Thus the only
available labels in $L$ are those of the two incident cycle edges, giving
\begin{equation}\label{eq:incident}
                  \D(x_i)\cap L=\{c_{i-1},c_i\}.
\end{equation}
In particular, every edge leaving $C$ has a label outside $L$.

It remains to show that each $t\in[m]\setminus L$ occurs on at
most one edge leaving $C$. Fix such a $t$ and let
\[
 A=\{i\in\{0,\ldots,2r-1\}:t\in\D(x_i)\}.
\]
All vertices of $C$ agree in coordinate $t$, so each $i\in A$
gives exactly one edge $x_ix_i^t$ leaving $C$.
We will prove that $|A|\le1$.
In the face through $x_0$ with free coordinates $L\cup\{t\}$, call
the layer containing $C$ the original layer and the other one
the opposite layer. For any vertex
$z$ of $G$ in the opposite layer we have
\begin{equation}\label{eq:match}
 \big(z(c_{i-1}),z(c_i)\big)=\big(x_i(c_{i-1}),x_i(c_i)\big)
                 \quad\Longrightarrow\quad i\in A.
\end{equation}
Indeed, any geodesic from $x_i$ to $z$ stays in this face and uses
only labels in $L\cup\{t\}$. If $z$ agrees with $x_i$ on both
coordinates $c_{i-1}$ and $c_i$, neither can occur on the geodesic.
By~\eqref{eq:incident}, the first label must then be $t$.

Suppose to the contrary that $|A|\ge2$. No two cyclically consecutive
indices belong to $A$, since otherwise $x_i,x_{i+1},x_{i+1}^t,x_i^t$
would form a $4$-cycle for some $i$.

\smallskip
\noindent\emph{Gaps in the cyclic order.}
Call a forward arc between successive members of $A$ a gap, and
measure its length in edges. Since the gap lengths sum to $2r$
and $|A|\ge2$, at least one gap has length at most $r$. Consider
any such gap and rotate the indices so that it runs from $0$ to
$s$, where $2\le s\le r$.
Since $s\le r$, the labels $c_0,\ldots,c_{s-1}$ are distinct.
They are exactly the coordinates in which $x_0$ and $x_s$ differ,
and flipping $t$ at both endpoints does not change this set.
Choose a geodesic $R$ from $x_0^t$ to $x_s^t$. It stays in the
opposite layer and uses these $s$ labels once each.

Fix $1\le j<s$. On the ordered pair of coordinates $(c_{j-1},c_j)$,
record a bit as $0$ if it agrees with $x_0$ and as $1$ otherwise.
The initial vertex $x_0^t$ has pattern $00$, whereas $x_j$ has
pattern $10$. If $c_{j-1}$ precedes $c_j$ on $R$,
the vertex just after the $c_{j-1}$-step has pattern $10$.
By~\eqref{eq:match}, this forces $j\in A$, contrary to the definition
of the gap.

Consequently $c_j$ precedes $c_{j-1}$, and the vertex just after the
$c_j$-step has pattern $01$. The same is true of $x_{r+j}$.
Indeed, the first $r$ steps from $x_0$ around $C$ flip all coordinates
in $L$, and the next $j$ steps flip $c_0,\ldots,c_{j-1}$ back. Hence
\[
 x_{r+j}=x_0^{\{c_j,\ldots,c_{r-1}\}}.
\]
By periodicity the incident labels at $x_{r+j}$ are precisely
$c_{j-1},c_j$. Applying~\eqref{eq:match} at that vertex gives $r+j\in A$ for
every $1\le j<s$. If $s\ge3$, then $r+1$ and $r+2$ would be
consecutive members of $A$. Hence $s=2$.

We have proved that every gap of length at most $r$ has length two.
For the gap from $0$ to $2$, we also obtained $r+1\in A$. The arcs
from $2$ to $r+1$ and from $r+1$ to $2r$ each have length $r-1$.
Since both endpoints of each arc belong to $A$, every remaining gap
lies entirely in one of these arcs and hence has length two.
Starting at $0$ and advancing two positions at a time now gives
$A=\{0,2,\ldots,2r-2\}$. As $r+1\in A$, we see that $r$ is odd.
Since $2r\ge8$, this implies $r\ge5$.

\smallskip
\noindent\emph{The obstruction in the opposite layer.}
For each even $i$, the path $x_ix_{i+1}x_{i+2}$ is a unique geodesic,
since a second two-edge path would give a $4$-cycle. The label $t$
is available at both endpoints and unavailable at the middle vertex.
By Lemma~\ref{lem:face}, there is a path from $x_i^t$ to $x_{i+2}^t$
with labels $c_{i+1},c_i$, in that order. These paths lie in the
opposite layer. Concatenating them for $i=0,2,\ldots,2r-2$ brings us
back to $x_0^t$ and gives a closed walk $W$ with label sequence
\begin{equation}\label{eq:word}
       (c_1,c_0)\ (c_3,c_2)\ (c_5,c_4)\ \cdots\
       (c_{2r-1},c_{2r-2}).
\end{equation}
Within each pair the labels are distinct. At a junction of two
pairs the consecutive labels are $c_i$ and $c_{i+3}$ for some
even $i$. They are distinct because their indices differ by three
and $r\ge5$. Since a label determines at most one edge at a given
vertex, $W$ is nonbacktracking.

By Corollary~\ref{cor:walk}, $W$ contains a contiguous geodesic
segment from $u$ to $v$ of length at least three whose label sequence
can also be realized in reverse order from $u$ to $v$. If the segment
starts at the first position of a displayed pair in~\eqref{eq:word},
its first two positions form such a pair. Otherwise its second and
third positions do. Fix this occurrence of $(c_{i+1},c_i)$, with $i$
even. Write $U$ and $V$ for the possibly empty strings of labels
before and after this pair in the segment, and use the superscript
$\mathrm{rev}$ for reversal. The two geodesics from $u$ to $v$ then
have label sequences
\[
       U\,c_{i+1}c_i\,V
       \qquad\text{and}\qquad
       V^{\mathrm{rev}}\,c_ic_{i+1}\,U^{\mathrm{rev}}.
\]
Let $\pi$ be the projection onto $(c_i,c_{i+1})$,
now recording agreement with $x_i$ as $0$ and disagreement as $1$.
Let $p$ and $q$ be the vertices reached from $u$ after the prefixes
$U$ and $V^{\mathrm{rev}}$, respectively. The chosen occurrence in
$W$ starts at $p=x_i^t$. Since the first geodesic has distinct labels,
neither $U$ nor $V$ contains $c_i$ or $c_{i+1}$. Thus neither prefix
changes the projected coordinates, and
\[
  \pi(q)=\pi(u)=\pi(p)=\pi(x_i^t)=\pi(x_i)=00.
\]
Starting at $p$, the steps $c_{i+1},c_i$ give the patterns
$00,01,11$. Starting at $q$, the steps $c_i,c_{i+1}$ give
$00,10,11$. In particular, the intermediate vertex $q^{c_i}$
of the second pair has pattern $10=\pi(x_{i+1})$. It is still in
the opposite layer, since the second geodesic starts there and
uses only labels in $L$. The coordinates of $\pi$ are precisely
the two incident labels at $x_{i+1}$. Thus~\eqref{eq:match} forces
$i+1\in A$, contradicting the fact that $i+1$ is odd.
Thus $|A|\le1$. Since at most one edge of a given label is incident
with any vertex, the result follows.
\end{proof}

\section{Proof of Theorem~\ref{thm:classification}}\label{sec:class}

\begin{proposition}\label{prop:every}
Let $G$ be a finite $k$-regular partial cube of girth six, where
$k\ge3$. Every three-edge path in $G$ lies on a convex hexagon.
\end{proposition}

\begin{proof}
The graph $G$ is $C_4$-free. Since $G$ is finite, there is a
geodesic $P=v_0\ldots v_n$ of maximum length among all unique
geodesics in $G$. Suppose that $n\ge3$. Let $a_j$ be the label of
$v_{j-1}v_j$ for $1\le j\le n$ and put $T=\D(v_n)\setminus\{a_n\}$.
For each $t\in T$, Lemma~\ref{lem:extend} shows that $t$ does not
occur on $P$ and that $Pv_n^t$ is geodesic. This extension is
nonunique, since otherwise it would be a unique geodesic of
length $n+1$. Lemma~\ref{lem:extend} therefore guarantees that
\[
 i(t)=\max\{j:0\le j<n,\ t\in\D(v_j)\}
\]
is well defined and satisfies $0\le i(t)\le n-2$. It also gives a convex
cycle $C_t$ of length $2(n-i(t)+1)$ containing the path
$v_{i(t)}\ldots v_nv_n^t$ as one half. The other half has the
same labels in reverse order. Thus the label set of $C_t$ is
$\{a_{i(t)+1},\ldots,a_n,t\}$.

Since $|T|=k-1\ge2$, choose $t_*\in T$ with
$i(t_*)=\min_{t\in T}i(t)$. If $i(t_*)\le n-3$, the cycle $C_{t_*}$
has length at least eight. Choose $b\in T\setminus\{t_*\}$.
As $b$ does not occur on $P$ and $b\ne t_*$, it does not occur on
$C_{t_*}$. Moreover,
\[
 i(t_*)\le i(b)\le n-2<n,
\]
so $v_{i(b)}$ and $v_n$ are distinct vertices of the subpath
$v_{i(t_*)}\ldots v_n$ of $C_{t_*}$. The label $b$ is available
at $v_{i(b)}$ by the definition of $i(b)$ and at $v_n$ because
$b\in T$. All vertices of $C_{t_*}$ agree in coordinate $b$.
Hence $v_{i(b)}v_{i(b)}^b$ and $v_nv_n^b$ are distinct edges leaving
$C_{t_*}$ with the same label, contrary to Theorem~\ref{thm:outside}.

We conclude that $n-2\le i(t_*)\le i(t)\le n-2$ for each $t\in T$.
Thus every label in $T$ is available at $v_{n-2}$. None occurs on $P$,
so in particular none equals $a_{n-2}$ or $a_{n-1}$. Consequently,
\[
       \D(v_n)\setminus\{a_n\}
           \ \subseteq\
       \D(v_{n-2})\setminus\{a_{n-2},a_{n-1}\}.
\]
Since $n\ge3$, the vertex $v_{n-2}$ is internal to $P$, and its two
incident path edges have distinct labels $a_{n-2},a_{n-1}$.
The left side has $k-1$ elements and the right side has $k-2$,
a contradiction. Thus $n\le2$.

Finally, the endpoints of a three-edge path are at distance one or
three because $G$ is bipartite. Distance one would give a $4$-cycle,
so the path is geodesic. Its first two edges form a unique geodesic,
since a second two-edge path would also give a $4$-cycle. The entire
path is nonunique by the bound just proved. Its last edge does not
backtrack, so Lemma~\ref{lem:extend} applies to its two-edge prefix.
In the notation of that lemma, $n=2$ and $0\le i\le n-2=0$.
Thus the entire path is one half of a convex cycle of length six.
\end{proof}

Proposition~\ref{prop:every} and the characterization in~\cite{Xie}
already imply Theorem~\ref{thm:classification} for $k\ge3$.
We give a direct proof to make the embedding explicit.

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
Let $G$ satisfy the hypotheses of the theorem, with $k\ge3$.
Consider a two-edge path $xyz$ with labels $a$ on $xy$ and $b$ on $yz$.
We claim that
\begin{equation}\label{eq:transport}
                    \D(x)\setminus\{a\}=\D(z)\setminus\{b\}.
\end{equation}
Indeed, let $c\in\D(x)\setminus\{a\}$ and put $w=x^c$. Then $w\ne y$,
and $w\ne z$ because $x$ and $z$ belong to the same part of the
bipartition. Hence $wxyz$ is a three-edge path. By
Proposition~\ref{prop:every}, it lies on a convex hexagon.
Opposite edges of any isometric even cycle have the same label,
by the argument at the start of the proof of
Theorem~\ref{thm:outside}. In particular, the labels around this
hexagon are $c,a,b,c,a,b$ in order. Thus $c\in\D(z)\setminus\{b\}$.
Reading the two-edge path backwards gives the reverse inclusion.

If $xy$ is an edge with label $a$, then
$\D(x)\cap\D(y)=\{a\}$, since a second common label $c$ would give
the $4$-cycle $(x,y,y^c,x^c,x)$. For the two-edge path above, both $a$
and $b$ belong to $\D(y)$. Taking the union of each side
of~\eqref{eq:transport} with $\D(y)$ gives
\[
                \D(x)\cup\D(y)=\D(y)\cup\D(z).
\]
Any two edges of a connected graph can be joined by a sequence of
edges in which consecutive edges share a vertex. Thus this union
is the same for every edge. Every remaining coordinate labels an
edge, so the common union is $[m]$. By inclusion--exclusion,
$m=k+k-1=2k-1$.

Write $S(w)=\{j\in[m]:w(j)=1\}$ for the support of $w$.
Choose a root $o$ and complement a fixed set of coordinates
throughout the embedding so that $S(o)=[m]\setminus\D(o)$.
This is possible by complementing exactly the coordinates where the
original support differs from the desired one. This operation
preserves all edge labels.

For any edge $uv$ with label $a$, the union and intersection
identities give
\[
 \D(v)=([m]\setminus\D(u))\cup\{a\},\qquad
 [m]\setminus\D(v)=\D(u)\setminus\{a\}.
\]
If $S(u)=[m]\setminus\D(u)$, then $a\notin S(u)$ and
$S(v)=S(u)\cup\{a\}=\D(v)$. If $S(u)=\D(u)$, then $a\in S(u)$
and $S(v)=S(u)\setminus\{a\}=[m]\setminus\D(v)$.
Induction along paths from $o$ shows that every vertex satisfies
one of these two support identities. In the first case the support
has size $k-1$ and every missing element can be added. In the second
case the support has size $k$ and every present element can be removed.

The image is therefore a nonempty subset of $V(M_k)$ closed under
taking neighbors in $M_k$. To see directly that $M_k$ is connected,
take two distinct lower sets $U,V$ and choose $a\in U\setminus V$
and $b\in V\setminus U$. Adding $b$ and then deleting $a$ gives
a two-edge path to a lower set closer to $V$. Thus all lower sets
lie in one component, and each upper set has a lower neighbor.
If the image were a proper subset, a path from a vertex in the image
to one outside it would have a first edge leaving the image,
contrary to closure under taking neighbors. Hence the image is all of $V(M_k)$.
The embedding is induced, so $G\cong M_k$.
\end{proof}

\noindent\textbf{Funding.}
This work was supported by the National Natural Science Foundation of China
(Grant No.~12671419) and by the Natural Science Foundation of Shandong
Province (Grant No.~ZR2024MA073).

\medskip
\noindent\textbf{Data availability.}
No datasets were generated or analyzed in this theoretical study.

\end{document}